\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{cb7dda3eb28125e4c664e8cdf8c3f0c325a82f027357a2203d32ae1be619b19a}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\card}[1]{\##1}
\newcommand{\rg}[1]{[#1]}
\DeclareMathOperator{\lpf}{lpf}

\title{Rough composites between consecutive squares are \texorpdfstring{$O(n/\log^2 n)$}{O(n/log\texttwosuperior n)} in every window}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Rough composites between consecutive squares}

\hypersetup{
  pdftitle={Rough composites between consecutive squares are O(n/log² n) in every window},
  pdfauthor={Yifeng Li},
  pdfsubject={For natural numbers n and m let C(n,m) be the number of integers x with n\textasciicircum 2 < x < (n+1)\textasciicircum 2 that are not prime and whose least prime factor exceeds m. We prove h\textasciicircum 2 C(n, floor(n/2\textasciicircum k)) <= 3276kn whenever 2\textasciicircum (10k+72h) <= n, and floor(log\_2 n)\textasciicircum 2 C(n, floor(n/2)) <= 3276 * 80\textasciicircum 2 * n for every n. We also prove a bound for rough pairs covered by the image of a box under a map of N\textasciicircum 2 into Z\textasciicircum 2 that separates points modulo m within blocks of side m, a twin prime structure of these composites for n >= 7, and a bound on C(n, floor(n/2)) by counts of primes and twin primes. All statements are proved in Lean 4.},
  pdfkeywords={rough numbers, consecutive squares, upper bound sieve, lattice points, twin primes, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
For natural numbers $n$ and $m$ let $C(n,m)$ be the number of integers $x$ with $n^2<x<(n+1)^2$
that are not prime and whose least prime factor exceeds $m$. We prove
$h^2C(n,\lfloor n/2^k\rfloor)\le3276kn$ whenever $2^{10k+72h}\le n$, and
$\lfloor\log_2n\rfloor^2C(n,\lfloor n/2\rfloor)\le3276\cdot80^2\cdot n$ for every $n$. We also prove
a bound for rough pairs covered by the image of a box under a map $\N^2\to\Z^2$ that separates
points modulo $m$ within blocks of side $m$, a twin prime structure of these composites for
$n\ge7$, and a bound on $C(n,\lfloor n/2\rfloor)$ by counts of primes and twin primes. All
statements are proved in Lean~4.
\end{abstract}


This note registers the five theorems of batch \texttt{B0018} of \cite{clarelab2026math}. Four of
them concern the integers between consecutive squares that are not prime and have no small
prime factor, and one bounds rough pairs in the image of a box. Each theorem below states exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

For $x\in\N$ let $\lpf(x)$ be the least prime factor of $x$ for $x\ge2$, with $\lpf(0)=2$ and
$\lpf(1)=1$ as in Mathlib. For $n\in\N$, $\lfloor\log_2n\rfloor$ is the largest $e\in\N$ with
$2^e\le n$ for $n\ge1$, and $0$ for $n=0$. We write $\rg N=\{j\in\N:j<N\}$. For $n,m\in\N$ let
\[
  C(n,m)=\card\{x\in\N : n^2<x<(n+1)^2,\ x\text{ is not prime},\ \lpf(x)>m\}.
\]

\begin{theorem}[Explicit bound on rough composites between consecutive squares]\label{thm:explicit}
For all $n,k,h\in\N$ with $2^{10k+72h}\le n$,
\[
  h^2\,C\bigl(n,\lfloor n/2^k\rfloor\bigr)\le3276\,k\,n .
\]
\end{theorem}

\begin{theorem}[Rough composites between consecutive squares are $O(n/\log^2n)$ in every window]\label{thm:half}
For every $n\in\N$,
\[
  \lfloor\log_2n\rfloor^2\,C\bigl(n,\lfloor n/2\rfloor\bigr)\le3276\cdot80^2\cdot n .
\]
\end{theorem}

\begin{theorem}[Rough pairs in the image of a box]\label{thm:chart}
Let $f\colon\N^2\to\Z^2$ be a map such that for every $m\ge1$ and all $u,v\in\N^2$ with
$\lfloor u_1/m\rfloor=\lfloor v_1/m\rfloor$, $\lfloor u_2/m\rfloor=\lfloor v_2/m\rfloor$,
$f(u)_1\equiv f(v)_1\pmod m$ and $f(u)_2\equiv f(v)_2\pmod m$ one has $u=v$. Let $h,W,H\in\N$
with $2^{8h}\le W$ and $2^{8h}\le H$, and let $S\subseteq\N^2$ be a finite set such that every
$z\in S$ satisfies $\lpf(z_1)>2^h$ and $\lpf(z_2)>2^h$ and equals $f(w)$ for some
$w\in\rg W\times\rg H$. Then
\[
  h^2\,\card S\le64\,W H .
\]
\end{theorem}

\begin{theorem}[Composites with a common least prime factor]\label{thm:collision}
Let $n\ge7$ and let $x<y$ be integers with $n^2<x,y<(n+1)^2$ that are not prime and satisfy
$\lpf(x)=\lpf(y)=p>\lfloor n/2\rfloor$. Then $y/p=x/p+2$, and $q=x/p$ is a prime with $n<q<2n$
such that $q+2$ is prime.
\end{theorem}

For $n\in\N$ let $\pi_1(n)$ be the number of primes $p$ with $\lfloor n/2\rfloor<p\le n$, and
$\tau(n)$ the number of primes $q$ with $n<q<2n$ such that $q+2$ is prime.

\begin{theorem}[Rough composites, primes and twin primes]\label{thm:count}
For every $n\ge7$,
\[
  C\bigl(n,\lfloor n/2\rfloor\bigr)\le\pi_1(n)+\min\bigl(\pi_1(n),\tau(n)\bigr).
\]
\end{theorem}

\section{Earlier work}\label{sec:earlier}

\emph{\Cref{thm:explicit}.} The theorem \texttt{Legendre.Strip.count} of \cite{LeLegendre}, in a Lean
repository on Legendre's conjecture, proves for $t\ge100000$, $t\le135\lfloor l/16\rfloor$ and
$2^{J+132\lfloor l/16\rfloor}\le n$ that $t^2$ times the number of integers $w$ with
$n^2<w\le n^2+2n$ that have no prime factor up to $2^l$ and a divisor in
$(\lfloor n/2^J\rfloor,n]$ is at most $210(J+1)n$. \Cref{thm:explicit} sieves by all primes up to
$\lfloor n/2^k\rfloor$ and holds for every $h$ with $2^{10k+72h}\le n$.

\emph{\Cref{thm:half}.} \cite[Section~1]{NadiotisL039} states, with a written derivation and
absolute implied constants, that the number of integers between $n^2$ and $n^2+2n$ free of primes up to
$\lfloor(n^2+2n)^{1/3}\rfloor$ that are products $pq$ of primes with $p\le n<q$ and
$P<p\le V$ is $\ll n/(\log n)^2$ uniformly for $n^{2/3}\le P<V\le\min(2P,n)$. The theorem
\texttt{Legendre.PairSieve.dyadic\_rough\_box} of \cite{LeLegendre} proves in Lean, for
$100000\le j\le\lfloor\log_2n\rfloor$, that every set of pairs $(p,q)$ with $2^j<p\le2^{j+1}$
and $n^2<pq\le n^2+2n$ whose entries have no prime factor up to $2^{16\lfloor j/134\rfloor}$ has
at most $210n/j^2$ elements. New in \cref{thm:half} is the bound for every $n$.

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directory \path{batches/B0018} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev/batches/B0018}{\texttt{\rev}}. The file
\path{batches/B0018/B0018/Statements/Basic.lean} defines the window $(n^2,(n+1)^2)$, the set
counted by $C(n,m)$, the primes counted by $\pi_1(n)$ and the primes counted by $\tau(n)$ as
\texttt{B0018.Statements.window}, \texttt{B0018.Statements.roughComposites},
\texttt{B0018.Statements.bandPrimes} and \texttt{B0018.Statements.twinStarts}. The file
\path{batches/B0018/B0018/Statements/Main.lean} states
\cref{thm:explicit,thm:half,thm:chart,thm:collision,thm:count} as the propositions
\texttt{B0018.Statements.RoughCompositeBound}, \texttt{B0018.Statements.HalfSieveBound},
\texttt{B0018.Statements.ChartBound}, \texttt{B0018.Statements.CofactorCollision} and
\texttt{B0018.Statements.CompositeCount}. The file \path{batches/B0018/B0018/Verify.lean} proves
them as the theorems \texttt{B0018.R0053}, \texttt{B0018.R0054},
\texttt{B0018.ChartBound\_holds}, \texttt{B0018.CofactorCollision\_holds} and
\texttt{B0018.CompositeCount\_holds} and prints their axioms. The batch is built with Lean~4
version~4.36.0 and Mathlib at commit \texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}